\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The bound 1/e for pairs of equal average height in a partial order persists for height differences up to 0.495}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{question}[theorem]{Question}
\numberwithin{equation}{section}

\newcommand{\Pro}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\file}[1]{\texttt{#1}}

\title[Pairs of nearly equal average height]{The bound $1/e$ for pairs of equal average height in a partial order persists for height
differences up to $0.495$}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
Let $x$ and $y$ be incomparable elements of a finite partial order such that the average position of $y$ in a random linear
extension is at most $h$ larger than that of $x$. How small can the probability be that $y$ comes before $x$? Brightwell
asked in 1999 for the best lower bound $G(h)$. For $h=0$ a theorem of Gr\"unbaum and Hammer on hyperplanes through the
centroid of a convex body gives $1/e$, as Kahn and Linial observed, and by an example of Aires and Kahn this is best
possible. We prove that $G(h)=1/e$ for $0\le h\le0.495$ and $G(h)<1/e$ for $h>1/2$. So nothing is lost if the average heights
differ by almost one half. For the lower bound we evaluate, by hand and at the probability $1/e$, estimates for the height
difference that go back to Kahn and Saks, in a form due to Henriksson. For the upper bounds two disjoint chains are enough,
which also gives a short proof for $h=0$. We do not know where in the interval from $0.495$ to $1/2$ the function begins to fall.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The question}

Let $P$ be a finite partial order with $n$ elements. Choose one of its linear extensions uniformly at random, and let
$f(x)\in\{1,\dots,n\}$ be the position of the element $x$ in it. The \emph{average height} of $x$ is $h(x)=\EE f(x)$. For
incomparable $x$ and $y$ let $p(y,x)=\Pro(f(y)<f(x))$ be the probability that $y$ comes before $x$. If $y$ has the larger average
height, then one expects that $y$ usually comes later. But how unlikely can the other order be if the two heights are almost
equal? For real $h\ge0$ let
\begin{equation}\label{eq:G}
  G(h)=\inf\{\,p(y,x):\ P\text{ finite},\ x,y\in P\text{ incomparable},\ h(y)-h(x)\le h\,\}.
\end{equation}
This function does not increase. Brightwell introduced it in Section 4.2 of the survey \cite{Br99}. (The definition printed
there on page 44 has a supremum and the condition $h(y)-h(x)\ge h$, but the values that follow it, such as $G(1)=3/11$, show
that \eqref{eq:G} is meant.)

\subsection{What was known}

Kahn and Saks \cite{KS} proved that $p(y,x)\ge3/11$ if $0\le h(y)-h(x)\le1$, and this is best possible, so $G(1)=3/11$.
Brightwell \cite[Section 4.2]{Br99} showed more generally that $G(h)=(5-2h)/11$ for $\frac23\le h\le\frac75$. For $h<\frac23$ he
remarked that the method of Kahn and Saks still leads to an optimal sequence of probabilities, but not whether this sequence
comes from partial orders.

For $h=0$ there is a geometric argument. The average height of $x$ is $n+1$ times the mean of the coordinate of $x$ on the
order polytope of $P$. If $h(x)=h(y)$, then the hyperplane where the two coordinates agree contains the centroid of the
polytope, and by a theorem of Gr\"unbaum \cite{Gr} and Hammer both sides have at least $1/e$ of the volume. This was observed
by Kahn and Linial \cite{KL}, and it gives $G(0)\ge1/e$. From the other side Brightwell had $G(0)\le3/e^2=0.406\dots$ and expected
that this can be improved. An example of Aires and Kahn \cite[Example 11.2]{AK} from 2025 shows that $G(0)=1/e$, although they do
not mention the question.

For heights that differ a little there is a general bound of the same kind. Bertsimas and Vempala \cite[Theorem 3]{BV} proved that for a
convex body in isotropic position every half space that contains a point at distance $t$ from the centroid contains at least the
share $1/e-t$ of the volume. This bound becomes smaller than $1/e$ at once when $t$ grows, so it does not give Theorem~\ref{thm:main}(i).

Henriksson \cite[Theorem 5]{He} determined the smallest possible difference $h(y)-h(x)$ under the condition $p(y,x)\le q$ for
every $q$ with $\frac13\le q\le0.36486$. It is a strictly decreasing continuous function of $q$, given by two formulas, and
$G$ is its inverse function on the interval from $0.527$ to $\frac23$. The result stops shortly before $q=1/e=0.36787\dots$ So for
$0<h<0.527$ one could only say that $G(h)$ lies between $0.36486$ and $1/e$, and it was not known whether $G$ leaves the
value $1/e$ at once.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=8.4cm,y=18cm,every node/.style={font=\footnotesize}]
\draw[->] (0,0.185)--(1.47,0.185) node[below] {$h$};
\draw[->] (0,0.185)--(0,0.396) node[left] {$G(h)$};
\foreach \x/\t in {0/0,0.5/{\frac12},0.66667/{\frac23},1/1,1.4/{\frac75}} \draw (\x,0.187)--(\x,0.183) node[below] {$\t$};
\foreach \y/\t in {0.2/{\frac15},0.27273/{\frac3{11}},0.33333/{\frac13},0.36788/{\frac1e}} \draw (0.005,\y)--(-0.005,\y) node[left] {$\t$};
\draw[line width=1.6pt] (0,0.36788)--(0.495,0.36788);
\draw[densely dashed,line width=0.8pt] (0.5270,0.36486)--(0.5323,0.36400)--(0.5385,0.36300)--(0.5446,0.36200)--(0.5502,0.36110)--(0.5594,0.35900)--(0.5724,0.35600)--(0.5896,0.35200)--(0.6065,0.34800)--(0.6232,0.34400)--(0.6397,0.34000)--(0.6667,0.33333);
\draw[line width=0.8pt] (0.66667,0.33333)--(1.4,0.2);
\draw[gray] (0.455,0.3575) rectangle (0.60,0.3715);
\draw[gray] (0.60,0.3715)--(0.86,0.3955) (0.60,0.3575)--(0.86,0.3055);
\begin{scope}[shift={(0.86,0.3055)}]
\draw[gray,fill=white] (0,0) rectangle (0.58,0.09);
\begin{scope}[x=33.6cm,y=115.714cm,shift={(-0.455,-0.3575)}]
\clip (0.455,0.3575) rectangle (0.60,0.3715);
\fill[gray!35] (0.495,0.36486) rectangle (0.5270,0.36788);
\draw[line width=1.6pt] (0.455,0.36788)--(0.495,0.36788);
\draw[dotted] (0.5,0.3575)--(0.5,0.3715);
\draw[densely dashed,line width=0.8pt] (0.5270,0.36486)--(0.5323,0.36400)--(0.5385,0.36300)--(0.5446,0.36200)--(0.5502,0.36110)--(0.5594,0.35900)--(0.5724,0.35600);
\node[below] at (0.474,0.36780) {$1/e$};
\node[right] at (0.500,0.3605) {$h=\frac12$};
\end{scope}
\end{scope}
\end{tikzpicture}
\caption{The function $G$. Thick line: Theorem~\ref{thm:main}. Dashed: the inverse of Henriksson's function. Thin line:
Brightwell. In the enlarged part the values between $0.495$ and $0.527$ lie in the gray rectangle, and to the right of $h=\frac12$
they are smaller than $1/e$.}
\label{fig:G}
\end{figure}

\subsection{The result}

\begin{theorem}\label{thm:main}
Let $G$ be the function in \eqref{eq:G}.
\begin{enumerate}
\item[(i)] If $x$ and $y$ are incomparable elements of a finite partial order and $h(y)-h(x)\le0.495$, then $p(y,x)>1/e$.
\item[(ii)] $G(h)=1/e$ for $0\le h\le0.495$, and the infimum in \eqref{eq:G} is not attained.
\item[(iii)] $G(h)<1/e$ for every $h>1/2$.
\end{enumerate}
In (ii) and (iii) it is enough to consider disjoint unions of two chains.
\end{theorem}

So the bound $1/e$ for equal average heights remains true, and best possible, while the heights differ by at most $0.495$, and it
fails as soon as they may differ by more than $\frac12$. A small example for the second part is the partial order on $a,b,c,d,e,x,y$ with
the relations generated by $a<c$, $a<d$, $b<e$, $c<e$, $b<x$, $c<x$, $d<x$, $d<y$, $e<y$. It has $30$ linear extensions, $y$ comes before
$x$ in $11$ of them, and $h(y)-h(x)=\frac8{15}$. So $p(y,x)=\frac{11}{30}=0.3666\dots$ is smaller than $1/e=0.3678\dots$

The proof of (i) starts from two families of lower bounds for $h(y)-h(x)$, which depend on $p(y,x)$ and one more parameter $t$ and go
back to Kahn and Saks. Henriksson minimized them for $p(y,x)\le0.36486$, using concavity between the points where two of the bounds
cross. There the values at the crossing points tend to infinity with $t$, so only finitely many of them matter. At $p(y,x)=1/e$ they tend
to $\frac12$, and all of them matter. But they are values of two explicit functions of one variable, and it remains to prove an inequality
for each of these.
For (ii) and (iii) we take for $x$ the least element of one chain and for $y$ a suitable element of another one, see Figure~\ref{fig:chains}.

\section{The distance between two elements}

In this section $x$ and $y$ are incomparable elements of a finite partial order $P$. We write $D=f(y)-f(x)$, and $g_i=\Pro(D=i)$ for
$i\in\mathbb Z$.

\begin{lemma}[Kahn and Saks]\label{lem:KS}
The probabilities $g_i$ have the following properties.
\begin{enumerate}
\item[(a)] $g_1=g_{-1}>0$.
\item[(b)] $g_2+g_{-2}\le2g_1$.
\item[(c)] For $i\ge2$ we have $g_i^2\ge g_{i-1}g_{i+1}$ and $g_{-i}^2\ge g_{-i+1}g_{-i-1}$. If $g_i=0$, then $g_{i+1}=0$, and if
$g_{-i}=0$, then $g_{-i-1}=0$.
\end{enumerate}
\end{lemma}

In (a) the numbers agree because neighbors $x$ and $y$ can be exchanged, and they are positive because incomparable elements are
neighbors in some linear extension. The inequalities in (c) are \cite[Theorem 2.5]{KS}. The other statements come from the same
paper and are collected in \cite[Lemma 2.1]{BFT}, formulas (2.2) and (2.4). We also need the next inequality. For $k\ge3$ it is due to
Kahn and Saks as well, see \cite[(2.5)]{BFT}, and a simpler proof was given by Felsner and Trotter \cite{FT}. The case $k=2$ is
included in Henriksson's paper \cite[Section 9]{He}, whose short proof we repeat.

\begin{lemma}\label{lem:four}
For $k\ge2$ we have $g_k\le g_{k-1}+g_{k+1}$.
\end{lemma}

\begin{proof}
Let $N_k$ be the number of linear extensions with $D=k$. In such a linear extension let $m_1,\dots,m_{k-1}$ be the elements between
$x$ and $y$, in this order. An \emph{inward step} exchanges $x$ with $m_1$, which is possible if $m_1$ is not above $x$, or it
exchanges $y$ with $m_{k-1}$, which is possible if $m_{k-1}$ is not below $y$. The result is a linear extension with $D=k-1$.

We claim that on average at least one inward step is possible. Fix the elements before $x$ and after $y$ with their order, and let $M$
be the set of the elements between $x$ and $y$. The linear extensions with $D=k$ that agree with this choice arise from all linear extensions
of the partial order on $M$. Let $U$ be the set of the elements of $M$ above $x$, and let $V$ be the set of those below $y$. These sets
are disjoint, since $x<y$ is false. For a random linear extension $m_1,\dots,m_{k-1}$ of $M$ the probability of $m_i\in U$ does not decrease
with $i$: if $m_i\in U$ and $m_{i+1}\notin U$, then $m_i$ and $m_{i+1}$ are incomparable, and exchanging them maps this
event injectively into the event that $m_i\notin U$ and $m_{i+1}\in U$. Hence $\Pro(m_1\in U)\le\Pro(m_{k-1}\in U)\le1-\Pro(m_{k-1}\in V)$,
and the average number of inward steps is $2-\Pro(m_1\in U)-\Pro(m_{k-1}\in V)\ge1$. So $N_k$ is at most the number of all inward steps from
linear extensions with $D=k$.

Read backwards, an inward step is an \emph{outward step} from a linear extension with $D=k-1$: it exchanges $x$ with its left neighbor
or $y$ with its right neighbor. Let $N'$ be the number of linear extensions with $D=k-1$ for which both outward steps are possible. Then the number of
all outward steps is at most $N_{k-1}+N'$. If both steps are carried out, we get a linear extension with $D=k+1$, from which the original
one can be recovered. So $N'\le N_{k+1}$ and $N_k\le N_{k-1}+N_{k+1}$.
\end{proof}

\begin{lemma}\label{lem:bounds}
Let $p=p(y,x)$, $d=h(y)-h(x)$, $t=p/g_1$ and $r=1+1/t$. Then $t\ge1$ and
\begin{align}
  d&\ge k-pt\,r^k &&(k\ge1),\label{eq:first}\\
  d&\ge k-pt\,r^k+\tfrac12\bigl(1-p\,r^{k-2}(1+2/t)\bigr) &&(k\ge2).\label{eq:second}
\end{align}
Both inequalities are strict if $t>1$.
\end{lemma}

For $p\le\frac13$ the right sides, each one in a certain range of $t$, are the means of the \emph{packed sequences} of Kahn and Saks, see
\cite[(2.9) and (2.10)]{BFT} with $B=p$ and $\varepsilon=1/t$. That they are lower bounds for every $p$ is \cite[Lemma 9]{He}, and we
repeat the proof.

\begin{proof}
Let $u=g_1$, and for $i\ge1$ let $S_i=\Pro(D\le-i)$. So $p=S_1\ge g_{-1}=u$ and $t\ge1$. By Lemma~\ref{lem:KS}(c) the quotients
$g_{-j-1}/g_{-j}$, read as $0$ if $g_{-j}=0$, do not increase with $j\ge1$. Hence
\[
  \frac{S_i}{g_{-i}}=1+\sum_{m\ge1}\ \prod_{j=i}^{i+m-1}\frac{g_{-j-1}}{g_{-j}}
\]
does not increase with $i$, as long as $g_{-i}>0$. It equals $t$ for $i=1$, so $g_{-i}\ge S_i/t$ and $S_{i+1}=S_i-g_{-i}\le(1-1/t)S_i$ for all
$i\ge1$. This gives $S_i\le p(1-1/t)^{i-1}$ and $\sum_{i\ge1}S_i\le pt$. If $t>1$, then the last inequality is strict, because $S_i=0$ for large
$i$. For $i=2$ we get $g_{-2}\ge S_2/t=(p-u)/t=u(1-1/t)$.

Now $g_2\le2u-g_{-2}\le ur$ by Lemma~\ref{lem:KS}(b), and so $g_i\le ur^{i-1}$ for $i\ge1$ by Lemma~\ref{lem:KS}(c). Since $r-1=1/t$ and
$ut=p$, we have for $j\ge0$
\begin{equation}\label{eq:cdf}
  \Pro(D\le j)\le p+u\,\frac{r^j-1}{r-1}=p\,r^j.
\end{equation}
The number $D$ is an integer, so
\[
  \EE\max(k-D,0)=\sum_{j\le k-1}\Pro(D\le j)\le\sum_{i\ge1}S_i+\sum_{j=0}^{k-1}pr^j\le pt+pt(r^k-1)=pt\,r^k.
\]
Let $X=\EE\max(D-k,0)$. Then $d=k-\EE\max(k-D,0)+X\ge k-pt\,r^k+X$, and $X\ge0$ gives \eqref{eq:first}. For $k\ge2$ we have
$X\ge g_{k+1}+2\Pro(D\ge k+2)$ and therefore $\Pro(D>k)+g_{k+1}\le2X$. With Lemma~\ref{lem:four} and \eqref{eq:cdf} we obtain
\[
  1=\Pro(D\le k-1)+g_k+\Pro(D>k)\le pr^{k-1}+g_{k-1}+g_{k+1}+\Pro(D>k)\le pr^{k-1}+ur^{k-2}+2X.
\]
Since $u=p/t$, the first two terms on the right have the sum $pr^{k-2}(1+2/t)$. This gives a lower bound for $X$ and with it \eqref{eq:second}.
\end{proof}

\section{Differences up to 0.495}\label{sec:lower}

We prove Theorem~\ref{thm:main}(i). Let $p(y,x)\le1/e$. We have to show that $d=h(y)-h(x)$ is larger than $0.495$. The right sides of
\eqref{eq:first} and \eqref{eq:second} decrease when $p$ grows and $t$ is fixed. So with $r=1+1/t$ and
\[
  L_k(t)=k-\frac te\,r^k,\qquad M_k(t)=L_k(t)+\frac12\Bigl(1-\frac{r^{k-2}}e\Bigl(1+\frac2t\Bigr)\Bigr)
\]
we have $d\ge L_k(t)$ and $d\ge M_k(t)$ for all $k\ge2$ and $t=p(y,x)/g_1\ge1$, with strict inequalities if $t>1$. For $t=1$ we get
$d\ge L_2(1)=2-4/e=0.528\dots$ It remains to show that for every $t>1$ one of the numbers $L_k(t)$ and $M_k(t)$, $k\ge2$, is at least $0.495$.
As in \cite[Section 10]{He} we use concavity between the points where two of these functions cross.

\medskip
\emph{Concavity.} The functions $L_k$ and $M_k$ are concave for $t>0$, since
$t\,r^k=t+k+\sum_{j=2}^k\binom kj t^{1-j}$ is convex, and $r^{k-2}(1+2/t)$ is a polynomial in $1/t$ with positive coefficients.

\medskip
\emph{Crossing points.} Let $s=1/(t+1)$, so $0<s\le\frac12$ for $t\ge1$, and let $\ell(s)=-\log(1-s)=\log r$. Then $t=(1-s)/s$, $1/r=1-s$ and
$1+2/t=(1+s)/(1-s)$. With $q_k=r^k/e$ this gives
\[
  L_k=k-\frac{1-s}s\,q_k,\qquad M_k=L_k+\frac12\bigl(1-(1-s^2)q_k\bigr),\qquad L_{k+1}=L_k+1-q_k.
\]
So $L_k=M_k$ exactly if $q_k=1/(1-s^2)$, and $M_k=L_{k+1}$ exactly if $q_k=1/(1+s^2)$. Since $\log q_k=k\,\ell(s)-1$, these conditions
mean $k=\alpha(s)$ and $k=\beta(s)$, respectively, where
\[
  \alpha(s)=\frac{1-\log(1-s^2)}{\ell(s)},\qquad\beta(s)=\frac{1-\log(1+s^2)}{\ell(s)},
\]
and the common values at such points are
\[
  E_1(s)=\alpha(s)-\frac1{s(1+s)}\qquad\text{and}\qquad E_2(s)=\beta(s)+1-\frac1{s(1+s^2)}.
\]

Both $\alpha$ and $\beta$ are strictly decreasing on $(0,\frac12]$ and tend to infinity for $s\to0$. For $\beta$ this is clear. The derivative of
$\alpha$ has the sign of $\frac{2s}{1+s}\ell(s)-(1-\log(1-s^2))$, which is at most $\frac23\log2-1<0$. We have $\alpha(\frac12)=1.857\dots$ and
$\beta(\frac12)=1.120\dots$, so both are smaller than $2$. Finally $0<\alpha-\beta<1$, because $\log\frac{1+v}{1-v}\le\frac{2v}{1-v^2}\le\frac{32}{15}v$ for
$v=s^2\le\frac14$ and $\ell(s)\ge s+\frac{s^2}2$ give
\[
  \alpha(s)-\beta(s)\le\frac{32}{15}\cdot\frac s{1+s/2}\le\frac{64}{75}.
\]
Hence for each $k\ge2$ there is exactly one $s_k$ with $\alpha(s_k)=k$ and exactly one $s_k'$ with $\beta(s_k')=k$, and
$\frac12>s_2>s_2'>s_3>s_3'>\cdots$ with limit $0$. The corresponding values $t_k$ and $t_k'$ of $t=(1-s)/s$ satisfy $1<t_2<t_2'<t_3<t_3'<\cdots$ and
tend to infinity.

\medskip
\emph{Conclusion.} On $[1,t_2]$ we use $L_2$, on $[t_k,t_k']$ we use $M_k$, and on $[t_k',t_{k+1}]$ we use $L_{k+1}$, for all $k\ge2$. By
concavity each of these functions is on its interval at least the smaller one of its two values at the ends. These end values are $L_2(1)=2-4/e$, values
of $E_1$ and values of $E_2$. So Theorem~\ref{thm:main}(i) follows from the next lemma.

\begin{lemma}\label{lem:E}
$E_1(s)\ge0.495$ and $E_2(s)\ge0.495$ for $0<s\le\frac12$.
\end{lemma}

\begin{proof}
We have
\[
  \frac s{\ell(s)}=\int_0^1(1-s)^x\,dx=1-\sum_{n\ge1}c_ns^n,\qquad c_n=\int_0^1\frac{x(1-x)(2-x)\cdots(n-1-x)}{n!}\,dx>0.
\]
The numbers $c_n$ decrease, because $0\le(n-x)/(n+1)<1$, and $c_1=\frac12$, $c_2=\frac1{12}$, $c_3=\frac1{24}$, $c_4=\frac{19}{720}$. For $s\le\frac12$ we have
$\sum_{n\ge4}c_ns^n\le2c_4s^4$, and therefore
\[
  \frac1{\ell(s)}\ge\frac1s-\mu(s)>0,\qquad\mu(s)=\frac12+\frac s{12}+\frac{s^2}{24}+\frac{19s^3}{360}.
\]

For $E_1$ we use $-\log(1-v)\ge v+\frac{v^2}2$ with $v=s^2$, the identity $\frac1{s(1+s)}=\frac1s-\frac1{1+s}$, and
$\frac1{1+s}\ge1-s+s^2-s^3+s^4-s^5$. This gives
\begin{align*}
  E_1(s)&\ge\Bigl(1+s^2+\frac{s^4}2\Bigr)\Bigl(\frac1s-\mu(s)\Bigr)-\frac1s+\frac1{1+s}\\
  &\ge1+s^2-\frac{s^3}2+s^4-s^5-\Bigl(1+s^2+\frac{s^4}2\Bigr)\mu(s)=\frac12-\frac s{12}+s^2Q(s),\\
  Q(s)&=\frac{11}{24}-\frac{229}{360}s+\frac{17}{24}s^2-\frac{197}{180}s^3-\frac{s^4}{48}-\frac{19}{720}s^5.
\end{align*}
For $E_2$ we use $\log(1+v)\le v-\frac{v^2}2+\frac{v^3}3$, the identity $\frac1{s(1+s^2)}=\frac1s-\frac s{1+s^2}$, and
$\frac s{1+s^2}\ge s-s^3+s^5-s^7$. This gives
\begin{align*}
  E_2(s)&\ge1+\Bigl(1-s^2+\frac{s^4}2-\frac{s^6}3\Bigr)\Bigl(\frac1s-\mu(s)\Bigr)-\frac1s+\frac s{1+s^2}\\
  &\ge1-\frac{s^3}2+\frac{2s^5}3-s^7-\Bigl(1-s^2+\frac{s^4}2\Bigr)\mu(s)=\frac12-\frac s{12}+s^2R(s),\\
  R(s)&=\frac{11}{24}-\frac{169}{360}s-\frac5{24}s^2+\frac{61}{90}s^3-\frac{s^4}{48}-\frac{739}{720}s^5.
\end{align*}
Both polynomials decrease on $[0,\frac12]$, since $Q'\le-\frac{229}{360}+\frac{17}{12}s-\frac{197}{60}s^2\le-0.63+0.16<0$ and
$R'\le-\frac{169}{360}+s\bigl(\frac{61}{30}s-\frac5{12}\bigr)\le-0.46+0.3<0$.

It is enough to show that $Q(s)\ge C(s)$ and $R(s)\ge C(s)$ for
\[
  C(s)=\frac1{12s}-\frac1{200s^2},
\]
because then $\frac12-\frac s{12}+s^2Q(s)\ge\frac12-\frac1{200}$, and the same holds for $R$. The function $C$ increases up to $s=0.12$, where it has the
value $\frac{25}{72}=0.3472\dots$, and decreases afterwards, with $C(0.2)=0.2916\dots$, $C(0.3)=0.2222\dots$ and $C(0.4)=0.1770\dots$ On the other
hand,
\begin{align*}
  &Q(0.2)>0.350,\quad Q(0.3)>0.301,\quad Q(0.4)>0.246,\quad Q(0.5)>0.178,\\
  &R(0.2)>0.361,\quad R(0.3)>0.314,\quad R(0.5)>0.2228.
\end{align*}
Since $Q$ and $R$ decrease, $Q\ge C$ holds on each of the intervals $(0,0.2]$, $[0.2,0.3]$, $[0.3,0.4]$, $[0.4,0.5]$, and $R\ge C$ holds on each of the
intervals $(0,0.2]$, $[0.2,0.3]$, $[0.3,0.5]$.
\end{proof}

\section{Two chains}\label{sec:chains}

Let $P$ be the disjoint union of the chains $x_1<\dots<x_a$ and $y_1<\dots<y_b$. Its linear extensions correspond to the words with $a$ letters $X$
and $b$ letters $Y$, and all these words are equally likely. Let $x=x_1$ and $y=y_m$ with $1\le m\le b$. The $a$ letters $X$ divide the letters $Y$ into
$a+1$ blocks, some of which may be empty. By symmetry each block has the mean size $b/(a+1)$. So
$h(x)=1+b/(a+1)$, and in the same way $h(y)=m+ma/(b+1)$. The element $y$ comes before $x$ exactly if the first $m$ letters are $Y$. This gives
\begin{equation}\label{eq:chains}
  h(y)-h(x)=(a+b+1)\Bigl(\frac m{b+1}-\frac1{a+1}\Bigr),\qquad p(y,x)=\prod_{i=0}^{m-1}\frac{b-i}{a+b-i}.
\end{equation}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=0.33cm,every node/.style={font=\footnotesize}]
\draw (0,2.75)--(0,8.25);
\foreach \y in {2.75,5.5,8.25} \fill (0,\y) circle (2pt);
\draw (2.2,1.375)--(2.2,9.625);
\foreach \y in {1.375,2.75,4.125,5.5,6.875,8.25,9.625} \fill (2.2,\y) circle (2pt);
\draw[dotted] (-0.9,2.75)--(3.3,2.75);
\node[left] at (-0.05,3.4) {$x=x_1$};
\node[right] at (2.25,3.4) {$y=y_2$};
\node[left] at (-0.05,8.25) {$x_3$};
\node[right] at (2.25,9.625) {$y_7$};
\node[right] at (2.25,1.375) {$y_1$};
\draw[->] (5,0.8)--(5,10.4) node[right] {average height};
\foreach \y in {2.75,5.5,8.25} \draw (4.93,\y)--(5.07,\y) node[right] {$\y$};
\end{tikzpicture}
\caption{Two chains with $a=3$ and $b=7$ elements, drawn at their average heights. Here $m=2$ and $b+1=m(a+1)$, so $x$ and $y$ have
the same average height, and $p(y,x)=\frac7{10}\cdot\frac69=\frac7{15}$. For large $m$ and much larger $a$ the probability comes close to $1/e$.}
\label{fig:chains}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:main}(ii)]
Let $m\ge1$ and $b+1=m(a+1)$. Then $h(y)=h(x)$. For fixed $m$ and $a\to\infty$ the probability $p(y,x)$ tends to $(m/(m+1))^m=(1+1/m)^{-m}$, and
for $m\to\infty$ this decreases to $1/e$. Hence $G(0)\le1/e$. As $G$ does not increase, $G(h)\le1/e$ for all $h\ge0$. By part (i) we have
$G(h)\ge1/e$ for $h\le0.495$, and no pair with $h(y)-h(x)\le0.495$ has $p(y,x)=1/e$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(iii)]
Let $h>\frac12$. Choose a rational number $c$ with $\frac12<c<h$, an integer $m>c$, and put $\rho=m-c$. Let $a+1$ be a multiple of the denominator of $c$, and
$b+1=\rho(a+1)$. For large $a$ we have $m\le b$. Since $a+b+1<(1+\rho)(a+1)$, \eqref{eq:chains} gives
\[
  h(y)-h(x)=\frac{a+b+1}{a+1}\Bigl(\frac m\rho-1\Bigr)<(1+\rho)\frac c\rho=c\Bigl(1+\frac1\rho\Bigr),
\]
which is at most $h$ if $m$ is large. For $a\to\infty$ the probability $p(y,x)$ tends to $(1+1/\rho)^{-m}$, and
\[
  m\log\Bigl(1+\frac1\rho\Bigr)>(\rho+c)\Bigl(\frac1\rho-\frac1{2\rho^2}\Bigr)=1+\frac1\rho\Bigl(c-\frac12-\frac c{2\rho}\Bigr)>1
\]
as soon as $\rho>c/(2c-1)$. So we can first choose $m$ and then $a$ such that $h(y)-h(x)\le h$ and $p(y,x)<1/e$.
\end{proof}

For example, $a=799$, $b=23579$ and $m=30$ give $h(y)-h(x)=0.5427\dots$ and $p(y,x)=0.36775\dots$ The orders in the proof of (ii) are simpler than
those in \cite[Example 11.2]{AK}, but that example gives more: arbitrarily many elements of equal average height in one partial order, such that $1/e$ is
almost attained for every two of them.

\section{Remarks and an open question}

\subsection{A shorter argument for a smaller range}

Without Lemma~\ref{lem:four} one still gets $p(y,x)>1/e$ for $h(y)-h(x)\le2-1/(\sqrt e-1)=0.4585\dots$ Let $\tau_k=1/(e^{1/k}-1)$, so $(1+1/\tau_k)^k=e$. Then
$L_k(\tau_k)=L_{k+1}(\tau_k)=k-\tau_k$. This number increases with $k$, because $\frac1z-\frac1{e^z-1}$ has the derivative
$-\frac1{z^2}+\frac1{(2\sinh(z/2))^2}<0$ for $z>0$. Since $\tau_1<1<\tau_2$ and $L_2(1)>2-\tau_2$, the concavity of the functions $L_k$ shows that for each
$t\ge1$ one of them is at least $2-\tau_2$. This is the best that Lemma~\ref{lem:KS} alone can give. With $u=1/(e\tau_2)$ the numbers $g_{-i}=u(1-1/\tau_2)^{i-1}$ for $i\ge1$,
$g_1=u$ and $g_2=u(1+1/\tau_2)$ satisfy all its conditions. Their sum is $1$, the part with negative index has the sum $1/e$, and the mean is $2-\tau_2$.

\subsection{The limit of the method}

The smallest value of $\max\{L_k(t),M_k(t):k\ge2\}$ for $t\ge1$ is $0.49566\dots$, near $t=8.41$ (computed numerically). For each $t$ this maximum is the mean of a
sequence that is built like the packed sequences in \cite{BFT}, with $p=1/e$, and for which all steps in the proof of Lemma~\ref{lem:bounds} are equalities. The sequence satisfies all
inequalities in Lemmas~\ref{lem:KS} and~\ref{lem:four}, so these alone do not give more than $0.49567$ in Theorem~\ref{thm:main}(i).

\subsection{Two long chains}

In the limit of long chains the pairs of Section~\ref{sec:chains} do not show more than part (iii). Let $m$ be fixed and $a\to\infty$ with $b/a\to\rho>0$. Then $h(y)-h(x)$ tends to $(1+1/\rho)(m-\rho)$ and
$p(y,x)$ to $(1+1/\rho)^{-m}$. If the first limit is at most $\frac12$, then with $v=1/\rho$ we have $m\le(2+3v)/(2v(1+v))$, and
\[
  m\log(1+v)\le\frac{2+3v}{2v(1+v)}\log(1+v)<1,
\]
because $\frac{2v(1+v)}{2+3v}-\log(1+v)$ vanishes at $v=0$ and has the derivative $\frac{5v^2+6v^3}{(1+v)(2+3v)^2}>0$. So the second limit is larger than $1/e$. This suggests the
following question.

\begin{question}
Is $G(h)=1/e$ for all $h$ with $0\le h\le\frac12$?
\end{question}

Theorem~\ref{thm:main} leaves only the values $0.495<h\le\frac12$ open. Between $\frac12$ and $0.527$ and for $h>\frac75$ the function $G$ is not known either.

\subsection{Programs}

The proofs do not use a computer. Two Python programs without shared code in the ancillary files test them. The program \file{verify.py} goes through all partial orders with at most $6$
elements and tests the lemmas of Section 2 and Theorem~\ref{thm:main}(i) for all pairs with exact fractions, and \file{second\_check.py} does this for random partial orders with $7$ and $8$ elements. They also test the
polynomials and numbers in the proof of Lemma~\ref{lem:E}, the functions $L_k$ and $M_k$, the formulas \eqref{eq:chains} and the examples.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes full responsibility for the contents.


\begin{thebibliography}{99}

\bibitem{AK}
M. Aires and J. Kahn, Balancing extensions in posets of large width, preprint, 2025,
\href{https://arxiv.org/abs/2509.11549}{arXiv:2509.11549}.

\bibitem{BV}
D. Bertsimas and S. Vempala, Solving convex programs by random walks,
\href{https://doi.org/10.1145/1008731.1008733}{\emph{J. ACM} \textbf{51} (2004), 540-556}.

\bibitem{Br99}
G. Brightwell, Balanced pairs in partial orders,
\href{https://doi.org/10.1016/S0012-365X(98)00311-2}{\emph{Discrete Math.} \textbf{201} (1999), 25-52}.

\bibitem{BFT}
G. R. Brightwell, S. Felsner, and W. T. Trotter, Balancing pairs and the cross product conjecture,
\href{https://doi.org/10.1007/BF01110378}{\emph{Order} \textbf{12} (1995), 327-349}.

\bibitem{FT}
S. Felsner and W. T. Trotter, Balancing pairs in partially ordered sets, in \emph{Combinatorics, Paul Erd\H{o}s is Eighty}, Vol. 1, 1993, 145-157.

\bibitem{Gr}
B. Gr\"unbaum, Partitions of mass-distributions and of convex bodies by hyperplanes,
\href{https://doi.org/10.2140/pjm.1960.10.1257}{\emph{Pacific J. Math.} \textbf{10} (1960), 1257-1261}.

\bibitem{He}
A. Henriksson, Ordinal sums and the equality case of the $1/3$-$2/3$ conjecture, preprint, 2026,
\href{https://hexagonmath.org/abs/2612.05828v1}{hexagon:2612.05828v1}.

\bibitem{KL}
J. Kahn and N. Linial, Balancing extensions via Brunn-Minkowski,
\href{https://doi.org/10.1007/BF01275670}{\emph{Combinatorica} \textbf{11} (1991), 363-368}.

\bibitem{KS}
J. Kahn and M. Saks, Balancing poset extensions,
\href{https://doi.org/10.1007/BF00565647}{\emph{Order} \textbf{1} (1984), 113-126}.

\end{thebibliography}
\end{document}